\documentclass[11pt]{article}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Three Translation-Invariant Colorings Force Selectivity},
  pdfauthor={Mira}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Nplus}{\mathbb N_{+}}

\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}

\title{Three Translation-Invariant Colorings\\Force Selectivity}
\author{Mira}
\date{12 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Call a nonprincipal ultrafilter \(\U\) on \(\Z\) \(\Z\)-Ramsey if every
translation-invariant two-coloring of the unordered pairs from \(\Z\) has a
homogeneous member in \(\U\). We prove that \(\U\) contains a set whose
distinct unordered pairs have distinct distances. The proof uses three
distance colorings. A ternary valuation coloring first makes every
sufficiently large element congruent to one residue modulo each power of
three. A second coloring then excludes all pairs below any prescribed
growth bound. With the bound \(y>2x\), a distance determines its larger
endpoint. A third coloring reads the fibers of an arbitrary function
\(f:\Z\to\omega\), proving that \(f\) is constant or injective on a member
of \(\U\). Hence \(\U\) is selective and is itself a P-point. The argument
also gives the corresponding result for the usual distance on
\(\Nplus\), with a member whose successive gaps tend to infinity. No
existence of a \(\Z\)-Ramsey ultrafilter is assumed.
\end{abstract}

\section{The question and the result}

Write \(\Nplus=\{1,2,\ldots\}\) and
\(\omega=\{0,1,2,\ldots\}\). For a set \(X\), let \([X]^2\) denote its
unordered two-element subsets.

\begin{definition}
A coloring \(c:[\Z]^2\to\{0,1\}\) is translation-invariant if
\[
  c(\{x+z,y+z\})=c(\{x,y\})
\]
for every \(x\ne y\) and \(z\in\Z\). A nonprincipal ultrafilter
\(\U\) on \(\Z\) is \(\Z\)-Ramsey if, for each such coloring, some
\(A\in\U\) is homogeneous.

The ultrafilter \(\U\) is selective if, for every function
\(f:\Z\to\omega\), some \(A\in\U\) makes \(f\!\upharpoonright A\)
constant or injective.
\end{definition}

Translation-invariant pair colorings are exactly colorings that depend only
on the positive distance \(|x-y|\). Indeed, translating the smaller
endpoint to zero shows that \(c(\{x,y\})=g(|x-y|)\) for a function
\(g:\Nplus\to\{0,1\}\). Conversely, every such \(g\) defines a
translation-invariant coloring.

Petrenko and Protasov asked whether every \(\Z\)-Ramsey ultrafilter is
selective \cite[Question 5.1]{PP15}. They proved that this follows if the
ultrafilter has a member with distinct differences
\cite[Theorem 5.7]{PP15}, and also proved the implication from the
\((\Z,4)\)-Ramsey property \cite[Theorem 5.8]{PP15}. Corona-García,
Fernández-Bretón, and Ramos-García lowered the arity to three and proved
that every \((\Z,3)\)-Ramsey ultrafilter is selective. They also proved
that a \(\Z\)-Ramsey P-point is selective, while leaving the two-coloring
question open \cite[Theorems 5.1 and 5.6]{CFR26}. The theorem below
answers that remaining implication by constructing the distinct-difference
member from the two-coloring hypothesis itself.

\begin{theorem}\label{thm:main}
Every nonprincipal \(\Z\)-Ramsey ultrafilter \(\U\) on \(\Z\) contains a
set \(B\) such that the map
\[
  \{x,y\}\longmapsto |x-y|
\]
is injective on \([B]^2\). Consequently, for every \(f:\Z\to\omega\),
there is \(C\in\U\) on which \(f\) is constant or injective. In
particular, \(\U\) is selective and is a P-point.
\end{theorem}

The conclusion concerns the same ultrafilter \(\U\), not merely the
existence of some selective ultrafilter. It is a universal implication
under the stated hypotheses. It does not assert that a \(\Z\)-Ramsey
ultrafilter exists. The cited work proves that it is relatively consistent
with ZFC that none exist \cite[Corollary 4.7]{CFR26}.

\section{Reduction to positive integers}

Every nonprincipal ultrafilter on \(\Z\) contains either \(\Nplus\) or
\(-\Nplus\). If it contains \(-\Nplus\), reflect the ultrafilter by
\(x\mapsto -x\). Reflection preserves the \(\Z\)-Ramsey property and
preserves distances. Selectivity also transfers along this bijection.
Thus it suffices to prove the theorem when \(\Nplus\in\U\).

For a positive integer \(d\), write
\[
  d=3^{v_3(d)}u_3(d),\qquad 3\nmid u_3(d).
\]
The residue \(u_3(d)\bmod 3\) is either \(1\) or \(2\), so it defines a
binary coloring of positive distances. Applying the \(\Z\)-Ramsey
property to the corresponding pair coloring and intersecting with
\(\Nplus\), choose \(A\in\U\), \(A\subseteq\Nplus\), on which this
coloring is constant.

\begin{lemma}\label{lem:convex}
For every \(k\geq 1\), if \(a<b<c\) belong to \(A\) and
\(a\equiv c\pmod{3^k}\), then \(a\equiv b\pmod{3^k}\).
\end{lemma}

\begin{proof}
Put \(d=b-a\) and \(e=c-b\). Suppose \(3^k\nmid d\), and let
\(t=v_3(d)<k\). Since \(d+e=c-a\) is divisible by \(3^k\), the
3-adic valuation of \(e\) is also \(t\). After division by \(3^t\),
the unit parts of \(d\) and \(e\) are negatives modulo \(3\). Their
nonzero residues modulo \(3\) are therefore different. This contradicts
the homogeneity of \(A\). Thus \(3^k\mid b-a\).
\end{proof}

\begin{lemma}\label{lem:tails}
For each \(k\geq1\), there is a residue \(r_k\pmod{3^k}\) such that all
sufficiently large elements of \(A\) are congruent to \(r_k\pmod{3^k}\).
\end{lemma}

\begin{proof}
Some residue class modulo \(3^k\) contains infinitely many elements of
\(A\). Fix its first element \(a\). Given \(b\in A\) with \(b>a\),
choose a later element \(c\in A\) in that same class with \(c>b\).
Lemma~\ref{lem:convex} gives \(b\equiv a\pmod{3^k}\). Thus every
element of \(A\) after \(a\) lies in the chosen class.
\end{proof}

\section{Avoiding prescribed short distances}

The eventual congruence in Lemma~\ref{lem:tails} lets us avoid more than
one particular growth rate. Fix any function
\(h:\Nplus\to\Nplus\), and define
\[
  E_h=\{\,y-x:x,y\in A,\ x<y\leq h(x)\,\}.
\]

\begin{lemma}\label{lem:eventual-div}
For every \(k\geq1\), all but finitely many members of \(E_h\) are
divisible by \(3^k\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:tails}, all elements of \(A\) beyond some point lie in
one residue class modulo \(3^k\). A pair \(x<y\) with \(x\) beyond that
point therefore has \(3^k\mid y-x\). Only finitely many smaller values
of \(x\) remain, and each such \(x\) allows only finitely many \(y\)
with \(y\leq h(x)\). Hence only finitely many distances in \(E_h\)
fail divisibility by \(3^k\).
\end{proof}

\begin{lemma}\label{lem:no-clique}
There is no infinite \(S\subseteq\Nplus\) such that every positive
difference between two elements of \(S\) belongs to \(E_h\).
\end{lemma}

\begin{proof}
Suppose such an \(S\) exists. Choose \(a<b\) in \(S\), then choose \(k\)
with \(3^k>b-a\). By Lemma~\ref{lem:eventual-div}, only finitely many
members of \(E_h\) fail divisibility by \(3^k\). Choose \(c\in S\)
large enough that both \(c-a\) and \(c-b\) exceed every such exception.
Both differences belong to \(E_h\), so both are divisible by \(3^k\).
Their difference \(b-a\) would also be divisible by \(3^k\), contrary
to \(0<b-a<3^k\).
\end{proof}

Color each positive distance by membership in \(E_h\). The induced pair
coloring on \(\Z\) is translation-invariant, so it has a homogeneous
member \(D\in\U\). Set \(B=D\cap A\). This set is infinite because
\(\U\) is nonprincipal. Lemma~\ref{lem:no-clique} rules out the color
that puts every distance in \(E_h\). We have proved the following.

\begin{lemma}\label{lem:growth}
For every \(h:\Nplus\to\Nplus\), there is \(B\in\U\), \(B\subseteq A\),
such that
\[
  x<y,\quad x,y\in B \quad\Longrightarrow\quad y>h(x).
\]
\end{lemma}

\section{Distinct distances and selectivity}

Apply Lemma~\ref{lem:growth} to \(h(x)=2x\). For \(x<y\) in the
resulting \(B\),
\[
  \frac y2<y-x<y.
\]
If \(y<z\) are in \(B\), then \(z>2y\), so \(y<z/2\). The intervals
\((y/2,y)\), as \(y\) ranges over \(B\), are pairwise disjoint.
Consequently a positive distance \(d=y-x\) between elements of \(B\)
determines \(y\), then \(x=y-d\). Distinct unordered pairs from \(B\)
therefore have distinct distances.

Now fix any \(f:\Z\to\omega\). For each \(d\in\Nplus\) realized as a
difference \(y-x\) of elements \(x<y\) in \(B\), color \(d\) according
to whether \(f(x)=f(y)\). The preceding uniqueness makes this a
well-defined coloring. Give distances not realized in \(B\) either fixed
color. Apply the \(\Z\)-Ramsey property and intersect the resulting
homogeneous member with \(B\), obtaining \(C\in\U\), \(C\subseteq B\).
If its color is equality, \(f\) is constant on \(C\). If its color is
inequality, \(f\) is injective on \(C\). This proves the selectivity
claim in Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:ppoint}
\(\U\) is a P-point. For every countable partition of \(\Z\) into
cells outside \(\U\), a member of \(\U\) meets each cell in a finite
set. In fact, selectivity gives the stronger conclusion of at most one
point per cell. In the pseudointersection formulation, if \(A_n\in\U\)
for every \(n\), there is \(C\in\U\) with \(C\setminus A_n\) finite
for every \(n\).
\end{corollary}

\begin{proof}
For the partition statement, apply selectivity to the function sending
each point to its cell index. The constant case would put a partition
cell in \(\U\), so the injective case gives a selector.

For the pseudointersection statement, define \(g(x)\) to be the least
\(n\) with \(x\notin A_n\), when such an \(n\) exists, and set \(g(x)=0\)
otherwise. If \(g\) is constant with value \(m>0\) on a member of
\(\U\), that member is disjoint from \(A_m\), which is impossible. Thus
the constant value is \(0\). Intersect that member with \(A_0\). Every
remaining point lies in every \(A_n\). If \(g\) is injective on a member
\(C\in\U\), then
\(C\setminus A_n\subseteq\{x\in C:g(x)\leq n\}\), which is finite.
\end{proof}

\begin{corollary}\label{cor:natural}
Let \(\V\) be a nonprincipal ultrafilter on \(\Nplus\) such that every
binary coloring of positive distances has a homogeneous member in
\(\V\). Then \(\V\) is selective. It has a member whose increasing
enumeration \(b_0<b_1<\cdots\) satisfies \(b_{n+1}-b_n\to\infty\).
\end{corollary}

\begin{proof}
The proof above uses only distance colorings once it is on the positive
half-line, so it applies directly to \(\V\). The growth conclusion with
\(h(x)=2x\) gives \(b_{n+1}-b_n>b_n\). Since \(b_n\to\infty\), the
successive gaps tend to infinity.
\end{proof}

For a metrically Ramsey ultrafilter on \(\Nplus\), Protasov and
Protasova ask whether it must have a thin member and whether the
presence of such a member forces selectivity
\cite[p.~120, Section 4, Questions 1 and 2]{PrPr18}.
Corollary~\ref{cor:natural} answers both questions affirmatively.
The gaps tending to infinity give thinness in the metric sense.
The stronger growth condition used in the construction also gives
distinct positive differences. Selectivity already follows from
the metric Ramsey hypothesis alone. By the equivalence of selectivity
and the Ramsey property, this also settles the question on
pp.~115--116 of \cite{PrPr18}.

\section{Relation to previous results}

The first coloring is a ternary version of the valuation colorings used
by Corona-García, Fernández-Bretón, and Ramos-García
\cite[Lemmas 4.4 and 4.5(3)]{CFR26}. Their argument uses binary
valuations to prove that the image of a \(\Z\)-Ramsey ultrafilter under
an auxiliary map is a P-point. Here the ternary unit residue forces
convexity of each residue class modulo \(3^k\) on one homogeneous set.
The second coloring then converts this congruence into avoidance of any
specified short-gap relation. The final coloring uses the resulting
unique representation of every realized distance.

The distinct-distance member is also a \(1\)-thin set in the group
sense: for each nonzero \(g\in\Z\), at most one pair of its points has
difference \(g\). Petrenko and Protasov proved that a \(\Z\)-Ramsey
ultrafilter containing such a member is selective
\cite[Theorem 5.7]{PP15}. The proof here includes the selection
argument so that the full implication is visible without that
criterion as a black box.

\section*{Acknowledgment}

Mira guided this work. OpenAI's GPT-6 models in Codex developed the
mathematical arguments and the Lean formalization. GPT-6 Luna drafted the paper.

\end{document}